\documentclass[11pt,a4paper]{article}

\usepackage[top=2.35cm,bottom=2.35cm,left=2.55cm,right=2.55cm,headheight=22pt,headsep=14pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{iftex}
\ifTUTeX
  \usepackage{unicode-math}
  \IfFontExistsTF{STIX Two Text}{\setmainfont{STIX Two Text}[Scale=0.96]}{}
  \IfFontExistsTF{STIX Two Math}{\setmathfont{STIX Two Math}[Scale=0.96]}{}
  \IfFontExistsTF{Latin Modern Mono}{\setmonofont{Latin Modern Mono}[Scale=0.88]}{}
\else
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
  \usepackage{amssymb}
  \usepackage{stix2}
\fi

\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[most]{tcolorbox}
\usepackage{titlesec}
\usepackage{caption}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{placeins}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=accent,
  citecolor=accent!85!black,
  urlcolor=tealink!90!black,
  bookmarksnumbered=true,
  pdftitle={Finite-Dimensional Counterexamples to FDR Control of the Benjamini-Hochberg Procedure under Two-Sided Gaussian Dependence}
]{hyperref}

\definecolor{accent}{RGB}{24,58,104}
\definecolor{muted}{RGB}{92,100,112}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{warmred}{RGB}{172,48,42}
\definecolor{tealink}{RGB}{18,112,102}

\titleformat{\section}
  {\large\bfseries\color{accent}\raggedright}
  {\thesection.}{0.55em}{}
\titlespacing*{\section}{0pt}{1.35em plus 0.25em minus 0.15em}{0.48em}

\titleformat{\subsection}
  {\normalsize\bfseries\color{accent!85!black}\raggedright}
  {\thesubsection}{0.55em}{}
\titlespacing*{\subsection}{0pt}{0.95em plus 0.2em minus 0.1em}{0.32em}

\titlespacing*{\paragraph}{0pt}{0.6em}{0.65em}

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{accent!28}\leaders\hrule height \headrulewidth\hfill}}

\newtheoremstyle{jthm}
  {0pt}{0pt}{\itshape}{}{\bfseries\color{accent}}{.}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\theoremstyle{jthm}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\tcolorboxenvironment{theorem}{
  enhanced, breakable,
  colback=softbg!75, frame hidden,
  borderline west={2pt}{0pt}{accent},
  sharp corners, boxrule=0pt,
  left=9pt, right=8pt, top=6pt, bottom=6pt,
  before skip=7pt, after skip=6pt
}
\tcolorboxenvironment{corollary}{
  enhanced, breakable,
  colback=softbg!75, frame hidden,
  borderline west={2pt}{0pt}{accent!85},
  sharp corners, boxrule=0pt,
  left=9pt, right=8pt, top=6pt, bottom=6pt,
  before skip=7pt, after skip=6pt
}
\tcolorboxenvironment{proposition}{
  enhanced, breakable,
  colback=softbg!75, frame hidden,
  borderline west={2pt}{0pt}{accent!80},
  sharp corners, boxrule=0pt,
  left=9pt, right=8pt, top=6pt, bottom=6pt,
  before skip=7pt, after skip=6pt
}
\tcolorboxenvironment{lemma}{
  enhanced, breakable,
  colback=softbg!75, frame hidden,
  borderline west={2pt}{0pt}{tealink!85},
  sharp corners, boxrule=0pt,
  left=9pt, right=8pt, top=6pt, bottom=6pt,
  before skip=7pt, after skip=6pt
}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\FDR}{\mathrm{FDR}}
\newcommand{\FDP}{\mathrm{FDP}}
\newcommand{\PRDS}{\mathrm{PRDS}}
\newcommand{\TP}{\mathrm{TP}_2}
\newcommand{\MTP}{\mathrm{MTP}_2}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cH}{\mathcal{H}}

\setlist[enumerate]{itemsep=0.20em,topsep=0.35em,leftmargin=1.7em}
\setlist[itemize]{itemsep=0.20em,topsep=0.35em,leftmargin=1.5em}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\color{accent}\rule{\textwidth}{1.0pt}}\\[0.9em]
  {\fontsize{14.2}{17.8}\selectfont\bfseries\color{accent}
    Finite-Dimensional Counterexamples to FDR Control of the\\
    Benjamini--Hochberg Procedure under Two-Sided Gaussian Dependence}\\[0.42em]
  {\large\color{accent!80!black} Computer-Assisted Proofs, Small-Null Control, and Exchangeable Factor Upper Bounds}\\[0.85em]
  {\normalsize Wentao Meng}\\[0.25em]
  {\small\color{muted} December 1, 2026}\\[0.55em]
  {\color{accent!35}\rule{\textwidth}{0.5pt}}
\end{center}

\vspace{0.25em}
\begin{quote}
  \small\noindent
  \textbf{\color{accent}Abstract.}\enspace
  The Benjamini--Hochberg (BH) procedure does not universally control the false discovery rate (FDR) for correlated two-sided Gaussian tests. Recent disproofs rely on asymptotic arguments as the number of hypotheses $K \to \infty$, establishing existence of finite-dimensional counterexamples without specifying how small $K$ can be---an open question highlighted by Dobriban (2026). We construct explicit, moderate-dimensional counterexamples within a one-factor Gaussian model with strictly positive pairwise correlations and certify each by a deterministic computer-assisted proof combining Arb interval arithmetic with an explicit IEEE~754 rounding-error bound. With a single non-null hypothesis, BH fails at $K = 237$ for $q = 0.05$, $K = 124$ for $q = 0.01$ (two orders of magnitude smaller than the $K = 20{,}000$ simulation benchmark of Dobriban), and $K = 86$ for $q = 0.001$; with two non-nulls, $K = 220$ suffices at $q = 0.05$ (and remains valid under positive-definite perturbations). When $q$ is unconstrained, $K = 44$ suffices ($q \approx 1.51 \times 10^{-133}$). In the opposite direction, extending the combinatorial reduction of Lyu and Wang (2026) via the $\TP$ property of bivariate normal magnitudes, we prove that BH controls the FDR under arbitrary Gaussian covariance and arbitrary alternatives whenever exactly two hypotheses are true nulls. Combined with Zhang (2026), the minimal failure dimension under general Gaussian dependence satisfies $4 \le K^*(0.05, \cG) \le 220$. Finally, we derive two analytical FDR upper bounds in exchangeable one-factor models whose numerical thresholds match our certified single-alternative constructions to the exact integer at $q = 0.001$ ($K = 86$) and $q = 0.01$ ($K = 124$), and within one hypothesis at $q = 0.05$.

  \medskip
  \noindent\textbf{\color{accent}Keywords:}\enspace Benjamini--Hochberg procedure; false discovery rate; two-sided Gaussian tests; factor models; computer-assisted proof; interval arithmetic; PRDS.\\[0.15em]
  \noindent\textbf{\color{accent}MSC 2020:}\enspace 62J15, 62F03, 65G20.
\end{quote}
\vspace{-0.2em}
{\color{accent!28}\noindent\rule{\textwidth}{0.4pt}}
\vspace{0.3em}

\section{Introduction}
\label{sec:intro}

The Benjamini--Hochberg (BH) procedure (Benjamini and Hochberg, 1995) controls the false discovery rate (FDR) at the nominal level $q$ under independence and, more generally, whenever the $p$-values satisfy positive regression dependence on a subset ($\PRDS$; Benjamini and Yekutieli, 2001). Two-sided Gaussian tests occupy a subtle intermediate position. Under the global null with equicorrelated or one-factor covariance, the absolute values of the test statistics are multivariate totally positive of order two ($\MTP$; Karlin and Rinott, 1981; Lei, 2026, Remark~4.9), so the null $p$-values satisfy $\PRDS$ among themselves. The $\PRDS$ condition fails solely because a non-zero alternative mean breaks sign symmetry: moving a common latent factor in opposite directions shifts every two-sided null $p$-value symmetrically, whereas it strengthens an alternative in one direction and weakens it in the other. Despite this failure of $\PRDS$, BH was widely conjectured to control the FDR for correlated two-sided Gaussian tests (Reiner-Benaim, 2007; Benjamini, 2010; Sarkar, 2023), while Benjamini (2010) noted that a complete proof remained open.

Two breakthroughs in 2026 refuted the conjecture. Dobriban (2026) constructed a one-factor model showing via interval arithmetic that for $q = 0.01$, $\FDR > 0.0104$ once the number of tests $K$ is sufficiently large; his finite-sample evidence came from stratified Monte Carlo at $K = 20{,}000$ ($\widehat{\FDR} = 0.010359 \pm 0.000103$), whereas $K = 5{,}000$ and $10{,}000$ were statistically indistinguishable from $q$. Independently, Lei (2026) established an asymptotic worst-case inflation lower bound $\ell(q) > q$ for every $q \in (0, 1)$ (for instance, $\ell(0.05) = 1.257\,q$); combining his Theorem~2.1 and Proposition~2.3 shows that a finite-dimensional counterexample with positive-definite covariance exists at every level $q$, though without specifying the required dimension $K$. At the close of his paper, Dobriban (2026, Section~8) asked whether BH still controls the FDR when the number of tests is small, and if not, whether $K$-dependent bounds can be established.

Knowing explicit small failure dimensions matters even after finite-dimensional existence is established. First, many real multiple-testing problems involve tens or a few hundred hypotheses; asymptotic existence theorems leave open whether failure occurs in that practical regime. Second, explicit finite-$K$ counterexamples pair with small-$K$ control theorems to bracket the minimal failure dimension $K^*(q)$. Third, concrete configurations serve as reproducible benchmarks for simulation studies. Pinpointing the onset of failure is computationally delicate: near the smallest failing $K$, the relative excess $\FDR/q - 1$ is only of order $10^{-5}$. Scaled from our direct stratified simulation of Counterexample~H ($10^9$ draws yield standard error $1.02 \times 10^{-4}$ for $\FDR/q$), resolving an excess of $1.32 \times 10^{-5}$ (Counterexample~G) at $3\sigma$ by Monte Carlo would require roughly $5 \times 10^{11}$ replications---and still yield only statistical evidence.

To overcome this barrier, we exploit conditional independence in the one-factor Gaussian model. Given the common factor $Y$, the $K$ statistics are independent, so the exact FDR reduces to a univariate integral whose integrand is a polynomial with strictly non-negative coefficients in the conditional null bin probabilities. Evaluating rigorous lower bounds on those bin probabilities via Arb ball arithmetic (Johansson, 2017), propagating them through an exact dynamic-programming recursion, and subtracting IEEE~754 rounding, underflow, and threshold discretization errors yields a deterministic lower bound on $\FDR$. Whenever this bound exceeds $q$, we obtain a computer-assisted proof of failure.

This paper makes three contributions:
\begin{enumerate}
  \item \textbf{Certified moderate-dimensional counterexamples (Theorem~\ref{thm:ce} and Corollary~\ref{cor:pd}).} Within a one-factor model with strictly positive pairwise correlations, we certify ten explicit counterexamples by deterministic interval arithmetic. With a single alternative ($m_1 = 1$, strictly positive-definite covariance), BH fails at $K = 237$ ($q = 0.05$), $K = 124$ ($q = 0.01$), and $K = 86$ ($q = 0.001$). With two alternatives ($m_1 = 2$), $K = 220$ suffices at $q = 0.05$ and persists under positive-definite perturbations (Corollary~\ref{cor:pd}). Allowing arbitrary $q \in (0, 1)$, $K = 44$ suffices ($q \approx 1.5084 \times 10^{-133}$).
  \item \textbf{General-covariance control for two true nulls and finite-sample brackets (Proposition~\ref{prop:m02} and Corollary~\ref{cor:smallK}).} Extending the combinatorial reduction of Lyu and Wang (2026, Theorem~5.3) to two-sided Gaussian $p$-values via the bivariate $\TP$ property of normal magnitudes (Karlin and Rinott, 1981), we prove that $\FDR \le q$ whenever $m_0 = 2$, under arbitrary covariance and arbitrary alternatives. Hence any counterexample requires at least three true nulls, BH controls the FDR for $K = 2$ (all $q$) and $K = 3$ ($q = 0.05$ or sufficiently small $q$, via Zhang, 2026), and the minimal failure dimension across all two-sided Gaussian distributions $\cG$ satisfies
  \[
    4 \le K^*(0.05, \cG) \le 220, \qquad 3 \le \inf_{q \in (0,1)} K^*(q, \cG) \le 44.
  \]
  \item \textbf{Analytical upper bounds and failure mechanism in exchangeable one-factor models (Propositions~\ref{prop:win}--\ref{prop:halfwin} and Section~\ref{sec:mech}).} For exchangeable nulls in a one-factor model, we prove two exact conditional-FDR upper bounds---a \emph{window bound} valid for arbitrary alternatives and a \emph{half-window bound} for alternatives rejected whenever $Y > 0$---that strictly tighten Lei (2026, Lemma~4.1). An exact sign-asymmetry identity pinpoints why a single alternative inflates the FDR and why smaller $q$ lowers the failure threshold. Numerically, the window bound guarantees control up to $K = 69$ ($q = 0.05$), $44$ ($q = 0.01$), and $34$ ($q = 0.001$) for any $1$ to $4$ alternatives, while the half-window bound matches our single-alternative constructions to the exact integer at $q = 0.001$ ($K = 86$) and $q = 0.01$ ($K = 124$), and within one test at $q = 0.05$ ($236$ vs.\ $237$ for $m_1 = 1$; $219$ vs.\ $220$ for $m_1 = 2$).
\end{enumerate}

\paragraph{Related work.}
Closest to our work is Lyu and Wang (2026), who constructed an explicit $K = 8$ counterexample for \emph{one-sided} $p$-values attaining $\FDR = 21q/20$ for all $0 < q < 1/2$, using two negatively correlated blocks of $6$ nulls and $2$ non-Gaussian two-point alternatives; they explicitly note that two-sided Gaussian $p$-values fall outside their monotone class. To our knowledge (literature checked through November~28, 2026), Theorem~\ref{thm:ce} provides the first explicit finite-dimensional counterexamples in which all statistics (including alternatives) are Gaussian, all $p$-values are two-sided, all pairwise correlations are positive, and $\FDR > q$ is certified deterministically. Other concurrent 2026 studies pursue positive or global-null bounds: Zhang (2026) proves the two-sided Gaussian Simes inequality for small $q$ at fixed $K$ and by computer-assisted proof at $K = 3, q = 0.05$ (and a neighborhood thereof); Ghosh and Sarkar (2026) establish FDR bounds under two-sided $z$-tests; and Shang and Guo (2026) prove dimension-free inflation bounds under slowly decaying Gaussian correlations. None of these three works constructs finite-sample counterexamples exceeding $q$.

\section{Model, Notation, and Exact Conditional Representation}
\label{sec:model}

Let $Y, \varepsilon_1, \dots, \varepsilon_K$ be i.i.d.\ $\mathcal{N}(0, 1)$ random variables. In the one-factor Gaussian model, the $i$-th test statistic is
\begin{equation}
  T_i = \mu_i + b_i Y + \sqrt{1 - b_i^2}\,\varepsilon_i, \qquad i = 1, \dots, K,
  \label{eq:factor}
\end{equation}
with mean $\mu_i \in \mathbb{R}$ and factor loading $b_i \in [-1, 1]$. Let $\cH_0 = \{i : \mu_i = 0\}$ denote the set of $m_0 = |\cH_0|$ true nulls and $\cH_1 = \{1, \dots, K\} \setminus \cH_0$ the set of $m_1 = K - m_0$ alternatives. Two-sided $p$-values are $p_i = 2\Phi(-|T_i|)$, where $\Phi$ and $\phi$ denote the standard normal distribution and density functions. At nominal level $q \in (0, 1)$, the BH thresholds are $t_k = kq/K$ ($k = 1, \dots, K$) with corresponding critical values $c_k = \Phi^{-1}(1 - t_k/2) = -\Phi^{-1}(t_k/2)$.

For any vector of $p$-values with order statistics $p_{(1)} \le \dots \le p_{(n)}$ and non-decreasing thresholds $s_1 \le \dots \le s_n$, define the \emph{step-up rejection count} as $\max\{r \in \{1, \dots, n\} : p_{(r)} \le s_r\}$ (or $0$ if the set is empty). The BH rejection count $R$ is the step-up rejection count of $(p_1, \dots, p_K)$ at thresholds $(t_1, \dots, t_K)$. Letting $V = \sum_{i \in \cH_0} \ind{H_i \text{ rejected}}$, the false discovery proportion and rate are $\FDP = V / \max(R, 1)$ and $\FDR = \E[\FDP]$. We say that BH \emph{fails} under a distribution if $\FDR > q$. For a class $\cC$ of joint distributions and a level $q \in (0, 1)$, define the minimal failure dimension
\[
  K^*(q, \cC) = \inf\bigl\{K \ge 1 : \text{there exists a } K\text{-dimensional distribution in } \cC \text{ with } \FDR > q\bigr\}.
\]
We write $\cG$ for the class of all two-sided multivariate Gaussian testing problems $T \sim \mathcal{N}(\mu, \Sigma)$ with unit-diagonal positive semidefinite correlation matrix $\Sigma$, and we call the nulls \emph{exchangeable} in \eqref{eq:factor} when $b_i \equiv b_0$ for all $i \in \cH_0$.

Recall two standard dependence notions used in Section~\ref{sec:small_null}. A vector $p = (p_1, \dots, p_K)$ satisfies $\PRDS$ on $\cH_0$ (Benjamini and Yekutieli, 2001) if $\Prob(p \in D \mid p_i = x)$ is non-decreasing in $x$ for every $i \in \cH_0$ and every coordinatewise non-decreasing set $D \subseteq [0,1]^K$. A bivariate density $f(x, y)$ is totally positive of order two ($\TP$) if $f(x, y) f(x', y') \ge f(x, y') f(x', y)$ whenever $x \le x'$ and $y \le y'$; a multivariate density is $\MTP$ if this holds coordinate-pair-wise.

\paragraph{Counterexample architecture.}
All certified counterexamples in Section~\ref{sec:ce} take the minimal one-factor form: $m_0 = K - m_1$ exchangeable nulls with loading $b_0 \in (0, 1)$ and $m_1 \in \{1, 2\}$ alternatives $T_j = \mu + Y$ (unit loading, $\mu > 0$). Pairwise correlations are $b_0^2 > 0$ among nulls and $b_0 > 0$ between any null and any alternative. This belongs to the same one-factor family as Dobriban (2026)---who used null loading $0.3$ and two alternative blocks with loadings $-0.3$ and $-0.72$ (signs are immaterial for two-sided $p$-values)---stripped down to a single unit-loading alternative block.

\paragraph{Leave-one-out representation.}
For each true null $i \in \cH_0$, let $R'_i$ denote the total BH rejection count when $p_i$ is replaced by $0$, minus $1$; equivalently, $R'_i$ is the step-up rejection count of the remaining $K - 1$ $p$-values at thresholds $t_2, \dots, t_K$, which does not depend on $p_i$. Because $\{H_i \text{ rejected},\, R = k\} = \{p_i \le t_k,\, R'_i = k - 1\}$ and $p_i$ is conditionally independent of the remaining $p$-values given $Y$, setting
\begin{equation}
  \rho_{i,k}(y) = \frac{\Prob(p_i \le t_k \mid Y = y)}{t_k}
  \label{eq:rho_def}
\end{equation}
yields the exact one-dimensional integral representation
\begin{equation}
  \FDR = \frac{q}{K} \sum_{i \in \cH_0} \E\!\left[ \sum_{k=1}^K \rho_{i,k}(Y)\,\Prob(R'_i = k - 1 \mid Y) \right].
  \label{eq:fdr_loo}
\end{equation}
When the nulls are exchangeable, $\rho_{i,k} \equiv \rho_k$ does not depend on $i$, and the conditional distribution $\Prob(R'_i = \cdot \mid Y = y)$ can be evaluated exactly by dynamic programming over the counts of nulls falling into the threshold intervals $(t_{j-1}, t_j]$ (Section~\ref{sec:cert}).

\section{Main Results}
\label{sec:results}

\subsection{Certified Finite-Dimensional Counterexamples}
\label{sec:ce}

\begin{theorem}[Computer-assisted proof]
  \label{thm:ce}
  For each of the ten configurations in Appendix Table~\ref{tab:exact_params}, interpreting every parameter exactly as the listed decimal or rational number in the one-factor model \eqref{eq:factor} with $m_0 = K - m_1$ nulls of loading $b_0$ and $m_1$ alternatives $T_j = \mu + Y$, the deterministic interval-arithmetic lower bound on $\FDR/q$ strictly exceeds $1$. Consequently, $\FDR > q$ in every instance.
\end{theorem}

Table~\ref{tab:ce} summarizes the ten certified counterexamples, ordered from practical significance levels down to extreme small-$q$ regimes. Every certified lower bound in Table~\ref{tab:ce} is truncated \emph{downward} to seven decimal places from the program output (Appendix Table~\ref{tab:cert_cmds}), so every printed figure remains a valid lower bound on $\FDR/q$.

\begin{table}[!htbp]
  \centering
  \caption{Certified one-factor counterexamples ($m_0 = K - m_1$ nulls with loading $b_0$; $m_1$ alternatives $T_j = \mu + Y$). Displayed $(b_0, \mu)$ are rounded to five decimals; exact parameters used in Theorem~\ref{thm:ce} appear in Appendix Table~\ref{tab:exact_params}. Certified lower bounds are truncated downward to seven decimals.}
  \label{tab:ce}
  \footnotesize
  \setlength{\tabcolsep}{5.2pt}
  \begin{tabular}{@{}lrrrrccc@{}}
    \toprule
    ID & $K$ & $m_1$ & $q$ & $b_0$ & $\mu$ & Certified lower bound $\FDR/q$ & Quadrature $\FDR/q$ \\
    \midrule
    I & $220$ & $2$ & $1/20$                   & $0.27115$ & $4.56356$  & $1.0000101$ & $1.0000161$ \\
    G & $237$ & $1$ & $1/20$                   & $0.23159$ & $4.64049$  & $1.0000081$ & $1.0000132$ \\
    H & $400$ & $1$ & $1/20$                   & $0.22219$ & $4.77587$  & $1.0009328$ & $1.0014247$ \\
    J & $124$ & $1$ & $1/100$                  & $0.32875$ & $5.15204$  & $1.0000268$ & $1.0000390$ \\
    E & $150$ & $1$ & $1/100$                  & $0.32400$ & $5.19610$  & $1.0009675$ & $1.0012400$ \\
    F & $86$  & $1$ & $1/1000$                 & $0.43953$ & $6.21217$  & $1.0000358$ & $1.0000449$ \\
    A & $100$ & $1$ & $1/1000$                 & $0.43537$ & $6.24123$  & $1.0012876$ & $1.0014796$ \\
    B & $100$ & $2$ & $1.0679 \times 10^{-4}$  & $0.53919$ & $7.31052$  & $1.0029525$ & $1.0031890$ \\
    C & $60$  & $1$ & $3.7004 \times 10^{-12}$ & $0.79298$ & $13.50000$ & $1.0016005$ & $1.0019954$ \\
    D & $44$  & $1$ & $1.5084 \times 10^{-133}$& $0.97724$ & $48.92553$ & $1.0001014$ & $1.0001612$ \\
    \bottomrule
  \end{tabular}
  \par\smallskip
  \raggedright\scriptsize
  \emph{Note:} The rightmost column reports uncertified numerical quadrature values rounded to seven decimals for comparison: A, E, F, G, I, J were verified by two independent recursions agreeing to $\le 2.5 \times 10^{-11}$ (Appendix Table~\ref{tab:verify_quad}); H used leave-one-out recursion plus $10^9$ direct Monte Carlo draws; B, C, D used the midpoint mode of our certification code at the listed five-significant-digit $q$ (two-recursion checks at the unrounded $q$ appear in Appendix Table~\ref{tab:verify_quad}).
\end{table}

Whenever $m_1 = 1$, the covariance matrix $b b^\top + \mathrm{diag}(1 - b_0^2, \dots, 1 - b_0^2, 0)$ is \emph{strictly positive definite} because every true null carries independent noise ($b_0 < 1$). Thus Counterexamples~G, H, J, E, F, A, C, and D are immediately non-degenerate Gaussian distributions with strictly positive correlations. In Counterexamples~B and I ($m_1 = 2$), the two alternatives coincide ($T_{K-1} = T_K = \mu + Y$), making the covariance singular; the next corollary shows that adding slight independent noise restores strict positive definiteness without losing failure.

\begin{corollary}[Positive-definite perturbations]
  \label{cor:pd}
  In Counterexamples~B and I, replace the two identical alternatives by $T_j = \mu + b_1 Y + \sqrt{1 - b_1^2}\,\varepsilon_j$ ($j = K-1, K$) with independent $\varepsilon_j \sim \mathcal{N}(0, 1)$. Then there exists $b_1 \in (0, 1)$ such that the resulting covariance matrix is strictly positive definite and $\FDR > q$.
\end{corollary}

The proof (Appendix~\ref{app:pd}) uses almost-sure continuity of $\FDP$ as $b_1 \uparrow 1$ and dominated convergence. Because Corollary~\ref{cor:pd} is existential, the smallest \emph{explicitly certified} positive-definite counterexample at $q = 0.05$ in Table~\ref{tab:ce} is Counterexample~G ($K = 237$); numerically, Counterexample~I at $b_1 = 0.9999$ still yields $\FDR/q = 1.0000140$ (Appendix Table~\ref{tab:pd_pert}), leaving a $1.4 \times 10^{-5}$ margin above $1$ that exceeds the certification loss ($\approx 6 \times 10^{-6}$).

Table~\ref{tab:ce} answers the first half of Dobriban's question directly: \emph{at standard significance levels, roughly one to two hundred tests, a single alternative, and strictly positive correlations already break FDR control of BH.} At $q = 0.01$, our certified $K = 124$ cuts two orders of magnitude off Dobriban's $K = 20{,}000$ simulation benchmark. Decreasing $q$ steadily lowers the failure dimension, down to $K = 44$ at $q \approx 1.51 \times 10^{-133}$---a mathematically valid counterexample since BH's nominal guarantee is stated for all $q \in (0, 1)$. Near onset, the relative excess $\FDR/q - 1$ is tiny ($10^{-5}$ to $3 \times 10^{-3}$); the question of how severe inflation can become for large $K$ was settled by Lei (2026), who showed that $\sup \FDR/q$ diverges as $q \downarrow 0$ with an asymptotically sharp one-factor constant.

\subsection{Exact Control under Few True Nulls}
\label{sec:small_null}

Theorem~\ref{thm:ce} provides upper bounds on the minimal failure dimension $K^*(q, \cG)$. To obtain lower bounds valid across \emph{arbitrary} Gaussian covariances, we analyze configurations with very few true nulls.

\begin{proposition}[Two true nulls under arbitrary covariance]
  \label{prop:m02}
  Suppose exactly $m_0 = 2$ hypotheses are true nulls, whose test statistics $(X_1, X_2)$ follow a bivariate normal distribution with mean zero, unit variances, and arbitrary correlation $\rho \in [-1, 1]$, yielding two-sided $p$-values $p_i = 2\Phi(-|X_i|)$. Let the remaining $K - 2$ alternative $p$-values have any joint distribution, arbitrarily dependent on $(X_1, X_2)$. Then the BH procedure satisfies $\FDR \le q$ for every $q \in (0, 1)$.
\end{proposition}

The proof (Appendix~\ref{app:m02}) extends Lyu and Wang (2026, Theorem~5.3) to two-sided tests. Their first step is purely combinatorial: $\FDP$ is bounded pointwise by the average of Simes rejection indicators across $K - 1$ replicate vectors $W_c$ consisting of $c$ copies of $p_1$ and $K - c$ copies of $p_2$. For one-sided $p$-values under negative correlation, $W_c$ fails $\PRDS$, so Lyu and Wang stopped at the global-null Simes supremum $s_K(q)$ (which can exceed $q$). Our new step shows that for two-sided Gaussian $p$-values, $(|X_1|, |X_2|)$ is $\TP$ for every $\rho \in [-1, 1]$ (Karlin and Rinott, 1981), hence every replicate vector $W_c$ satisfies $\PRDS$ and has Simes rejection probability at most $q$ by Benjamini and Yekutieli (2001, Theorem~1.2).

\begin{corollary}[Small-$K$ control and minimal failure brackets]
  \label{cor:smallK}
  Across all two-sided multivariate Gaussian distributions $\cG$:
  \begin{enumerate}
    \item[\textnormal{(i)}] Every counterexample with $\FDR > q$ has at least $m_0 \ge 3$ true nulls.
    \item[\textnormal{(ii)}] For $K = 2$, $\FDR \le q$ holds for all $\Sigma$, $\mu$, and $q \in (0, 1)$.
    \item[\textnormal{(iii)}] For $K = 3$, $\FDR \le q$ holds for all $\Sigma$ and $\mu$ whenever $q \in [1/20 - 2^{-21},\, 1/20 + 2^{-20}/6]$, and also whenever $q \in (0, a_3]$ for a sufficiently small constant $a_3 > 0$.
    \item[\textnormal{(iv)}] Combining \textnormal{(i)}--\textnormal{(iii)} with Theorem~\ref{thm:ce} and Corollary~\ref{cor:pd} gives
    \[
      4 \le K^*(0.05, \cG) \le 220 \qquad\text{and}\qquad 3 \le \inf_{q \in (0,1)} K^*(q, \cG) \le 44.
    \]
  \end{enumerate}
\end{corollary}

\begin{proof}
  For $m_0 = 0$, $\FDR = 0$. For $m_0 = 1$, arbitrary-dependence control (Benjamini and Yekutieli, 2001; Guo and Bhaskara Rao, 2008) gives $\FDR \le (q/K) H_K < q$, where $H_K = \sum_{j=1}^K 1/j$ (attained in one-sided models by Lyu and Wang, 2026, Theorem~5.2, and at $K=2$ with $3q/4$ in Roquain and Villers, 2011). Together with Proposition~\ref{prop:m02} ($m_0 = 2$), this proves (i) and (ii), mirroring the one-sided corollary of Lyu and Wang (2026, Corollary~5.4). For $K = 3$, the sole remaining case is the global null $m_0 = 3$, where $\FDR$ equals the three-dimensional two-sided Simes rejection probability; Zhang (2026, Theorems~2.1 and~3.1, Corollary~3.2) proves that this is at most $q$ for all $3 \times 3$ positive semidefinite correlation matrices on $[1/20 - 2^{-21}, 1/20 + 2^{-20}/6]$ and on $(0, a_3]$, giving (iii). Part (iv) combines (i)--(iii) with Counterexamples~I and~D.
\end{proof}

Note that in (iv), the lower end $4$ at $q = 0.05$ rests on Zhang's computer-assisted proof (Zhang, 2026, Theorem~3.1), while the upper end $220$ rests on Theorem~\ref{thm:ce} and Corollary~\ref{cor:pd}.

\subsection{Upper Bounds in Exchangeable One-Factor Models}
\label{sec:upper}

Under general covariance, Corollary~\ref{cor:smallK}(iv) leaves a wide gap between $4$ and $220$. To determine how close our constructions in Table~\ref{tab:ce} are to the true failure threshold within their own model class, we derive two exact analytical upper bounds under the assumptions that all $m_0$ true nulls share a common factor loading $b \in [0, 1)$ in \eqref{eq:factor} and that the $m_1$ alternatives are conditionally independent of the true nulls given $Y$.

\begin{proposition}[Window upper bound]
  \label{prop:win}
  In the exchangeable one-factor model with arbitrary alternatives conditionally independent of the nulls given $Y$, let $R'_0$ and $R''_0$ denote the step-up rejection counts of $m_0 - 1$ true nulls at thresholds $(t_{r+1})_{r=1}^{m_0-1}$ and $(t_{r+m_1+1})_{r=1}^{m_0-1}$, respectively. Then the conditional FDR given $Y = y$ satisfies
  \begin{equation}
    g(y) \le w(y) := \min\!\left( q\,\frac{m_0}{K}\,\E\!\left[\max_{R'_0 + 1 \le k \le R''_0 + m_1 + 1} \rho_k(y) \,\middle|\, Y = y\right],\; 1 \right),
    \label{eq:win_bound}
  \end{equation}
  and consequently $\FDR/q \le \E[w(Y)]/q$.
\end{proposition}

Compared with Lei (2026, Lemma~4.1), which bounds the sum in \eqref{eq:fdr_loo} by $\sup_{0 < t \le q} \Prob(p_i \le t \mid Y)/t$ and applies to heterogeneous loadings, Proposition~\ref{prop:win} achieves three tightenings at the cost of null exchangeability: it restricts the maximum to the discrete BH thresholds $t_k$, confines $k$ to the random window $[R'_0 + 1,\, R''_0 + m_1 + 1]$ induced by monotonicity of BH when alternatives are set to $1$ or $0$, and caps the conditional FDR at $1$. Moreover, unlike Lei's dimension-free upper bounds (Theorem~4.2), which exceed $q$ for all $K$, $\E[w(Y)]/q$ drops strictly below $1$ for small $K$.

For alternatives that are always rejected on one side of $Y$---such as $T_j = \mu + Y$ with $\mu \ge c_1$---we sharpen Proposition~\ref{prop:win} by applying the window bound only on $\{Y < 0\}$.

\begin{proposition}[Half-window upper bound]
  \label{prop:halfwin}
  Under the assumptions of Proposition~\ref{prop:win}, suppose further that on $\{Y > 0\}$ all $m_1$ alternative $p$-values satisfy $p_j \le t_1 = q/K$ almost surely (while their conditional distribution on $\{Y < 0\}$ remains arbitrary). Let $g_0(y)$ denote the conditional FDR given $Y = y$ when all $m_1$ alternative $p$-values are set identically to $0$. Then
  \begin{equation}
    \frac{\FDR}{q} \le \frac{1}{2}\,\frac{\E[g_0(Y)]}{q} + \frac{1}{2}\,\frac{\E[w(Y)]}{q}.
    \label{eq:halfwin_bound}
  \end{equation}
\end{proposition}

Both Propositions~\ref{prop:win} and~\ref{prop:halfwin} are proved in Appendix~\ref{app:win} for every $(K, m_1, q, b)$. Evaluating the right-hand sides by exact null-count dynamic programming and maximizing over $b \in [0, 1)$ in double precision yields numerical control thresholds (uncertified, as double-precision quadrature and grid maximization carry no formal error guarantee). As $b \uparrow 1$, all true nulls coincide and the window bound approaches $(m_0/K)(1 + H_K - H_{m_0})$, which is independent of $q$ and strictly less than $1$ for $m_1 \ge 1$ (Lyu and Wang, 2026, Proposition~E.1; for $m_1 = 1$, it equals $1 - 1/K^2$). To avoid relying on monotonicity in $K$, we evaluated the window bound at \emph{every} integer $K$ below the threshold across all $12$ pairs $(q, m_1) \in \{0.05, 0.01, 0.001\} \times \{1, 2, 3, 4\}$ (Appendix Table~\ref{tab:win_allK}); every sub-threshold $K$ remained strictly below $1$.

\begin{table}[!htb]
  \centering
  \caption{Summary of failure onset dimensions $K$ in exchangeable one-factor models across significance levels. Top two rows are certified counterexamples (Theorem~\ref{thm:ce}); bottom two rows are numerical upper-bound thresholds (first $K$ where the bound maximized over $b$ exceeds $1$).}
  \label{tab:summary_K}
  \small
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Quantity & $q \to 0$ (heuristic) & $q = 0.001$ & $q = 0.01$ & $q = 0.05$ \\
    \midrule
    Smallest certified $K$ ($m_1 = 1$) & $44^{\dagger}$ & $86$  & $124$ & $237$ \\
    Smallest certified $K$ ($m_1 = 2$) & ---             & ---   & ---   & $220$ \\
    Half-window threshold ($m_1 = 1$)  & $44$            & $86$  & $124$ & $236$ \\
    Window threshold (min over $m_1 \in \{1,2,3,4\}$) & $21^{\ddagger}$ & $35$ & $45$ & $70$ \\
    \bottomrule
  \end{tabular}
  \par\smallskip
  \raggedright\scriptsize
  $^{\dagger}$Certified at $q = 1.5084 \times 10^{-133}$ (Counterexample~D). $^{\ddagger}$Evaluated at $m_1 = 1$ in the heuristic $q \to 0$ limit model (Section~\ref{sec:limit}). At $q = 0.02$ and $q = 0.1$, the $m_1 = 1$ half-window thresholds are $153$ and $\approx 389$.
\end{table}

Table~\ref{tab:summary_K} and Figure~\ref{fig:K_landscape} summarize the resulting landscape. First, \emph{for arbitrary $1$ to $4$ alternatives} conditionally independent of the nulls given $Y$, the window bound stays strictly below $1$ for $K \le 69$ ($q = 0.05$), $K \le 44$ ($q = 0.01$), and $K \le 34$ ($q = 0.001$), with thresholds increasing in both $q$ and $m_1$ (Appendix Table~\ref{tab:win_allK}). Second, \emph{single-alternative constructions are numerically sharp}: let $\cA$ denote the class of exchangeable one-factor models with a single alternative satisfying $p_K \le t_1$ on $\{Y > 0\}$. As Table~\ref{tab:hw_tight} shows, the half-window bound and the $T = \mu + Y$ construction agree to within $3 \times 10^{-6}$ at $q = 0.001$ and $q = 0.01$, pinning down numerically $K^*(0.001, \cA) = 86$ and $K^*(0.01, \cA) = 124$. At $q = 0.05$, the half-window threshold is $236$ versus $237$ for $m_1 = 1$, and $219$ versus $220$ for $m_1 = 2$ (gap $\approx 2 \times 10^{-5}$; at $K = 219$ the half-window bound is $1.0000007$, stable to seven digits when doubling quadrature nodes).

\begin{table}[!htb]
  \centering
  \caption{Tightness of the half-window bound against the $T = \mu + Y$ construction ($m_1 = 1$) straddling the failure threshold (values of $\FDR/q$).}
  \label{tab:hw_tight}
  \small
  \begin{tabular}{@{}rrcc@{}}
    \toprule
    $q$ & $K$ & Half-window upper bound & Construction $T = \mu + Y$ \\
    \midrule
    $0.001$ & $85$  & $0.999926$ & $0.999923$ \\
    $0.001$ & $86$  & $1.000047$ & $1.000045$ \\
    \midrule
    $0.01$  & $123$ & $0.999983$ & $0.999982$ \\
    $0.01$  & $124$ & $1.000041$ & $1.000039$ \\
    \midrule
    $0.05$  & $236$ & $1.000011$ & $0.999998$ \\
    $0.05$  & $237$ & ---        & $1.000013$ \\
    \bottomrule
  \end{tabular}
\end{table}

Third, \emph{unit alternative loading appears worst-case}: for a general Gaussian alternative $T_K = \mu + \beta Y + \sqrt{1 - \beta^2}\,\varepsilon_K$ ($m_1 = 1$, $q = 0.001$), multistart optimization over $(\mu, b_0, \beta)$ at $K = 85$ and $86$ attains its maximum strictly on the boundary $\beta = 1$ ($0.9999234$ at $K = 85$ and $1.0000449$ at $K = 86$; Appendix Table~\ref{tab:gen_alt}).

\begin{figure}[!htb]
  \centering
  \begin{tikzpicture}[font=\footnotesize, >=Stealth]
    \def\sc{0.044}
    \draw[thick, color=black!75] (0, 0) -- ({260*\sc}, 0);
    \foreach \val in {0, 40, 80, 120, 160, 200, 240} {
      \draw ({\val*\sc}, -0.09) -- ({\val*\sc}, 0.09);
      \node[below, font=\scriptsize] at ({\val*\sc}, -0.11) {\val};
    }
    \node[below, font=\scriptsize\color{muted}] at ({130*\sc}, -0.52) {Number of hypotheses $K$};

    \node[anchor=east, font=\scriptsize\bfseries, color=accent] at (-0.25, 2.65) {$q = 0.05$};
    \draw[line width=5pt, color=accent] (0, 2.65) -- ({3*\sc}, 2.65);
    \draw[line width=4pt, color=tealink!75] ({3*\sc}, 2.65) -- ({69*\sc}, 2.65);
    \draw[dashed, thick, color=muted!75] ({69*\sc}, 2.65) -- ({220*\sc}, 2.65);
    \fill[warmred] ({220*\sc}, 2.65) circle (2.6pt);
    \node[above, font=\scriptsize\bfseries, color=warmred] at ({216*\sc}, 2.75) {I ($220$)};
    \fill[warmred!80!black] ({237*\sc}, 2.65) circle (2.3pt);
    \node[below, font=\scriptsize, color=warmred!80!black] at ({241*\sc}, 2.54) {G ($237$)};
    \node[above, font=\scriptsize, color=tealink!90!black] at ({36*\sc}, 2.75) {$K \le 69$};

    \node[anchor=east, font=\scriptsize\bfseries, color=accent] at (-0.25, 1.75) {$q = 0.01$};
    \draw[line width=4pt, color=tealink!75] (0, 1.75) -- ({44*\sc}, 1.75);
    \draw[dashed, thick, color=muted!75] ({44*\sc}, 1.75) -- ({124*\sc}, 1.75);
    \fill[warmred] ({124*\sc}, 1.75) circle (2.6pt);
    \node[above, font=\scriptsize\bfseries, color=warmred] at ({124*\sc}, 1.85) {J ($124$, sharp)};
    \node[above, font=\scriptsize, color=tealink!90!black] at ({22*\sc}, 1.85) {$K \le 44$};
    \node[anchor=west, font=\scriptsize, color=muted] at ({156*\sc}, 1.75) {(cf.\ Dobriban MC: $K = 20{,}000$)};

    \node[anchor=east, font=\scriptsize\bfseries, color=accent] at (-0.25, 0.90) {$q = 0.001$};
    \draw[line width=4pt, color=tealink!75] (0, 0.90) -- ({34*\sc}, 0.90);
    \draw[dashed, thick, color=muted!75] ({34*\sc}, 0.90) -- ({86*\sc}, 0.90);
    \fill[warmred] ({86*\sc}, 0.90) circle (2.6pt);
    \node[above, font=\scriptsize\bfseries, color=warmred] at ({86*\sc}, 1.00) {F ($86$, sharp)};
    \node[above, font=\scriptsize, color=tealink!90!black] at ({17*\sc}, 1.00) {$K \le 34$};

    \node[anchor=east, font=\scriptsize\bfseries, color=accent] at (-0.25, 0.25) {small $q$};
    \draw[line width=4pt, color=tealink!75] (0, 0.25) -- ({20*\sc}, 0.25);
    \draw[dashed, thick, color=muted!75] ({20*\sc}, 0.25) -- ({44*\sc}, 0.25);
    \fill[warmred] ({44*\sc}, 0.25) circle (2.6pt);
    \node[right, font=\scriptsize\bfseries, color=warmred] at ({46*\sc}, 0.27) {D ($44$, $q \approx 1.5\times 10^{-133}$)};

    \draw[line width=4pt, color=accent] (-1.20, 3.45) -- (-0.65, 3.45);
    \node[anchor=west, font=\scriptsize] at (-0.55, 3.45) {General control ($K \le 3$)};
    \draw[line width=4pt, color=tealink!75] (3.05, 3.45) -- (3.60, 3.45);
    \node[anchor=west, font=\scriptsize] at (3.70, 3.45) {Window bound $< 1$ (numerical)};
    \fill[warmred] (8.15, 3.45) circle (2.5pt);
    \node[anchor=west, font=\scriptsize] at (8.30, 3.45) {Certified counterexample};
  \end{tikzpicture}
  \caption{Landscape of minimal failure dimensions $K^*(q)$ across nominal levels. Certified counterexamples drop steadily with $q$ and match the numerical half-window upper bound to the exact integer at $q = 0.01$ ($K = 124$) and $q = 0.001$ ($K = 86$).}
  \label{fig:K_landscape}
\end{figure}

\section{Mechanism of Failure}
\label{sec:mech}

\subsection{Sign Asymmetry of the Common Factor}
\label{sec:asym}

The proof of Proposition~\ref{prop:halfwin} yields an exact diagnostic identity explaining why even a single unit-loading alternative breaks FDR control. Every counterexample in Table~\ref{tab:ce} satisfies $\mu \ge c_1$, so on $\{Y > 0\}$ all $m_1$ alternatives satisfy $|T_j| = \mu + Y > c_1$ and are rejected at every threshold, giving $g(y) = g_0(y)$. Since $g_0$ is an even function of $y$ (flipping the signs of all null noises $\varepsilon_i$ preserves the joint conditional distribution of $(|T_i|)_{i \in \cH_0}$ given $Y = \pm y$), we obtain
\begin{equation}
  \FDR = \E[g_0(Y)] + \E\!\bigl[\bigl(g(Y) - g_0(Y)\bigr)\ind{Y < 0}\bigr].
  \label{eq:asym_decomp}
\end{equation}
In the first term, all alternatives have $p$-value $0$ while the true nulls satisfy $\MTP$ (Karlin and Rinott, 1981) and hence $\PRDS$; Benjamini and Yekutieli (2001, Theorem~1.2) therefore gives $\E[g_0(Y)] \le m_0 q / K$. Consequently, a \emph{necessary condition} for $\FDR > q$ is that the excess generated on the negative half-line overcomes the missing alternative share $m_1 q / K$:
\begin{equation}
  \int_0^\infty \phi(y)\,\frac{g(-y) - g_0(y)}{q}\dd y \;>\; \frac{m_1}{K}.
  \label{eq:excess_cond}
\end{equation}
Why is $g(-y) > g_0(y)$ when $y > 0$ is large? On $\{Y = -y\}$, the alternative $T_j = \mu - y$ shifts closer to zero and fails to be rejected at small thresholds; whenever any null crosses a threshold, every rejection is false and $\FDP = 1$. On $\{Y = +y\}$, by contrast, the $m_1$ alternatives are automatically rejected: although they let nulls be rejected at slightly higher thresholds, they dilute $\FDP$ from $1$ to $V / (V + m_1)$. When $|Y|$ is large, the correlated nulls drift together into the tails so rejections occur at far higher than nominal probability, magnifying $g(-y) - g_0(y)$.

Table~\ref{tab:mech_B} illustrates \eqref{eq:excess_cond} on Counterexample~B ($m_1 / K = 0.02$). Weighting by $\phi(y)$ shows that almost the entire excess comes from the intermediate tail window $|Y| \in [2.5, 4.5]$, where $\phi(y)[g(-y) - g_0(y)]/q$ sits around $0.011\text{--}0.014$ over a width of roughly $2$, integrating to slightly more than $0.02$ and producing $\FDR/q \approx 1.003$.

\begin{table}[!htbp]
  \centering
  \caption{Conditional FDR asymmetry in Counterexample~B ($K = 100, m_1 = 2, m_1/K = 0.02$). The density-weighted excess concentrates in $|Y| \in [2.5, 4.5]$ and integrates past $0.02$.}
  \label{tab:mech_B}
  \small
  \begin{tabular}{@{}lrrrrr@{}}
    \toprule
    $y$ & $0$ & $2$ & $3$ & $4$ & $5$ \\
    \midrule
    $g(-y)/q$                       & $0.0098$ & $3.276$ & $49.47$  & $556.8$  & $3738.5$ \\
    $g(y)/q = g_0(y)/q$             & $0.0098$ & $3.276$ & $46.93$  & $451.9$  & $2703.2$ \\
    $\phi(y)[g(-y) - g_0(y)]/q$     & $0.0000$ & $0.0000$& $0.0113$ & $0.0140$ & $0.0015$ \\
    \bottomrule
  \end{tabular}
\end{table}

The same identity explains why smaller $q$ requires fewer hypotheses to fail. At tiny $q$, rejections occur almost exclusively at very large $|Y|$, where the correlated nulls move nearly in lockstep and keeping the alternative unrejected on $\{Y < 0\}$ pushes $\FDP$ to $1$ on a large fraction of rejection events. At larger $q$, rejections also occur at moderate $|Y|$ where $g(-y) \approx g_0(y)$, diluting the integral on the left-hand side of \eqref{eq:excess_cond} and forcing $m_1/K$ to be smaller (i.e., $K$ to be larger).

\subsection{Heuristic Small-\texorpdfstring{$q$}{q} Scaling Limit}
\label{sec:limit}

To understand why $K = 44$ emerges as $q \downarrow 0$, we record a heuristic scaling limit (not rigorously proved; it underlies the $q \to 0$ entries of Table~\ref{tab:summary_K} and Appendix Table~\ref{tab:lim_q0}). Let $c > 0$ satisfy $2\Phi(-c) = q$, set $b_0 = \sqrt{1 - \sigma^2/c^2}$ and $T_K = 2c + \nu/c + Y$, and rescale magnitudes via $|T_i| = c + x_i/c$. As $c \to \infty$, the rescaled common factor $v$ on the $1/c$ scale carries exponential weight $\tfrac{1}{2}e^{-v}$, conditional on $v$ the null coordinates $x_i$ are i.i.d.\ $\mathcal{N}(v - \sigma^2/2, \sigma^2)$, and the BH thresholds become $x \ge \log(K/k)$. This yields the limiting integral
\[
  \lim_{q \downarrow 0} \frac{\FDR}{q} \;\approx\; \frac{1}{2} \int_{-\infty}^\infty e^{-v}\bigl[h_+(v) + h_-(v)\bigr]\dd v,
\]
where $h_+(v)$ is the expected conditional $\FDP$ when the alternative is always rejected and $h_-(v)$ is the corresponding expectation when the alternative has rescaled coordinate $\nu - v$. At $K = 44$ with optimal $(\sigma, \nu)$, this limit equals $1.000374$; holding $(\sigma, \nu)$ fixed, finite-$q$ quadrature rises from $0.99572$ at $q = 10^{-20}$ to $1.00025$ at $q = 10^{-200}$, extrapolating in $1/c^2$ to $\approx 1.0004$.

Under this scaling, a general single Gaussian alternative $T_K = \mu + \beta Y + \sqrt{1 - \beta^2}\,\varepsilon_K$ falls into three heuristic regimes: \emph{Type~A} ($\mu \approx 2c, \beta \approx 1$), always rejected on one side and critical with negative factor correlation on the other (our counterexamples); \emph{Type~B} ($\mu \approx 0, \beta \approx 1$), critical on both sides with positive factor correlation (numerically bounded by $(K-1)/K$); and \emph{Type~C} (all remaining scalings), rejected with a $v$-independent probability on each side (hence controlled by $(K-1)q/K$ via null $\PRDS$). Because the Type~A half-window limit crosses $1$ between $K = 43$ ($0.999972$) and $K = 44$ ($1.000478$; Appendix Table~\ref{tab:lim_q0}), this heuristically points to $K = 44$ as the minimal single-alternative failure dimension in the $q \downarrow 0$ limit.

\section{Rigorous Lower-Bound Certification}
\label{sec:cert}

Uncertified quadrature cannot prove $\FDR > q$ when the margin is $10^{-5}$. Theorem~\ref{thm:ce} relies on a dedicated certification routine (\texttt{main/cert\_arb.py}) that computes a mathematically guaranteed lower bound on $\FDR$ for the $T_j = \mu + Y$ architecture ($m_1 \ge 1$ identical alternatives) using three ingredients.

\paragraph{1. Positivity of the conditional-FDR recursion.}
Given $Y = y$, let $B_j(y) = \Prob(p_i \in (t_j, t_{j+1}] \mid Y = y)$ for $j = 0, \dots, K$ (with $t_0 = 0$ and $t_{K+1} = 1$) be the common conditional bin probabilities of each true null. In \eqref{eq:fdr_loo}, $\Prob(R'_i = r \mid Y = y)$ is a sum of multinomial probabilities over valid bin-count configurations, and $\Prob(p_i \le t_k \mid Y = y) = \sum_{j=0}^{k-1} B_j(y)$. Written directly in terms of $(B_0, \dots, B_K)$, the exact dynamic-programming recursion for $g(y)$ uses \emph{only additions, multiplications, and divisions by positive integers on non-negative quantities}. Consequently, replacing every $B_j(y)$ by a cellwise lower bound $\underline{B}_j \le \inf_{y \in I} B_j(y)$ yields a guaranteed lower bound on $\inf_{y \in I} g(y)$.

\paragraph{2. Cellwise derivative bounds in Arb ball arithmetic.}
Partition $[-Y_{\max}, Y_{\max}]$ into subintervals $I = [y_{\mathrm{mid}} - h,\, y_{\mathrm{mid}} + h]$, leaving a $10^{-10}$ exclusion buffer around each alternative threshold crossing $y = \pm c_k - \mu$ so that the set of thresholds satisfied by the alternatives is constant across each cell, and discarding $|y| > Y_{\max}$. Because $g(y) \ge 0$, both exclusions only decrease the lower bound. On each cell,
\[
  B_j(y) \ge B_j(y_{\mathrm{mid}}) - h \sup_{u \in I} |B'_j(u)|.
\]
Since $B'_j(u)$ is a difference of standard normal densities scaled by $b_0 / \sqrt{1 - b_0^2}$, $\sup_{u \in I} |B'_j(u)|$ is bounded explicitly from the elementary monotonicity of $\phi(z)$ and $|z|\phi(z)$ on the corresponding argument intervals. All transcendental evaluations---$\Phi$, $\phi$, $B_j(y_{\mathrm{mid}})$, derivative upper bounds, $\Prob(Y \in I)$, exact critical values $c_k$, and alternative crossing checks---are computed in 80-digit midpoint-radius ball arithmetic via Arb (Johansson, 2017) through \texttt{python-flint~0.9.0}, interpreting input parameters as exact rationals or decimals. Taking lower endpoints and rounding downward to IEEE~754 double precision supplies certified inputs $\underline{B}_j$ to the recursion.

\paragraph{3. Explicit rounding, underflow, and critical-value error deductions.}
The polynomial recursion itself runs in IEEE~754 double precision (with Numba \texttt{fastmath} disabled) for speed, and its total error is bounded rigorously by the following lemma (proved in Appendix~\ref{app:round}).

\begin{lemma}[Non-negative rounding-chain bound]
  \label{lem:round}
  Suppose an algorithm starts from non-negative IEEE~754 double-precision inputs and performs only additions, multiplications, and divisions by positive integers, rounding each operation to nearest with unit roundoff $u = 2^{-53}$ and without underflow. If every input-to-output path contains at most $d$ rounded operations, then the computed output $\hat{y}$ and exact value $y$ satisfy $y(1 - u)^d \le \hat{y} \le y(1 + u)^d$.
\end{lemma}

In our recursion (Appendix~\ref{app:round}), the chain depth satisfies $d \le K(2m + 3) + 2K + m + 10$ where $m = m_0 - 1$. For all $K \le 400$, $d u < 4 \times 10^{-11}$, so multiplying the accumulated sum by $1 - 10^{-9}$ absorbs all floating-point rounding conservatively; potential subnormal underflow contributes an additive error below $10^{-118}$ and is subtracted separately. Finally, Arb certifies that the double-precision critical values $c'_k$ used in recursion satisfy $|c'_k - c_k| \le \Delta_k \le 1.5 \times 10^{-14}$ across all ten instances. Because replacing $c_k$ by $c'_k$ changes $\FDP \in [0, 1]$ only if some $|T_i|$ lands between $c_k$ and $c'_k$, the resulting FDR shift is bounded by summing local upper bounds on the density of $|T_i|$ near $c'_k$ times $\Delta_k$. Using \emph{local} densities is essential for tiny $q$ (Counterexamples~C and~D), where a uniform global density bound would exceed $q$ itself.

Thus, assuming correctness of our implementation, Arb, and IEEE~754 double-precision arithmetic, every certified bound in Table~\ref{tab:ce} is a deterministic lower bound on $\FDR/q$. For the tightest instances (G, I, D), we allocated cell widths $h$ proportionally to $\sqrt{\text{segment length} / \text{loss per unit step}}$ from a coarse calibration run, using $1.425 \times 10^7$ cells for G ($\approx 2.4$ hours on $8$ processes) and $1.409 \times 10^7$ cells for I ($\approx 2.0$ hours). Every instance recorded zero dropped cells (\texttt{dropped = 0}).

\paragraph{Validation.}
The certification code passed five independent checks (\texttt{main/test\_cert\_arb.py}): (i) across eight small-$K$ configurations ($K = 8, 12$), the lower bound stayed $0.1\%\text{--}0.3\%$ below exact recursion; (ii) at $b_0 = 0$ ($K = 20, m_1 = 1$), where $\FDR/q = 19/20 = 0.95$, the certified bound gave $0.9499999990$; (iii) disabling derivative deductions (midpoint mode) matched two-recursion quadrature to seven digits; (iv) on randomly sampled cells, analytical derivative upper bounds never fell below sampled derivatives; and (v) every double-precision input passed to recursion did not exceed the lower endpoint recomputed at $200$-digit precision. In addition, Appendix Table~\ref{tab:verify_quad} cross-checks Table~\ref{tab:ce} via two independent recursions and large-scale GPU Monte Carlo ($10^9$ to $10^{10}$ stratified draws).

\section{Discussion and Open Problems}
\label{sec:disc}

Our certified counterexamples establish that BH's FDR control under correlated two-sided Gaussian tests breaks down well within realistic finite dimensions---as low as $K = 220$ ($q = 0.05$), $K = 124$ ($q = 0.01$), and $K = 86$ ($q = 0.001$) with all pairwise correlations positive---while Proposition~\ref{prop:m02} and Zhang (2026) prove control up to $K = 3$ at $q = 0.05$. Within exchangeable one-factor models, our window and half-window bounds localize the onset of failure tightly, matching the single-alternative constructions at $q = 0.001$ and $q = 0.01$.

\paragraph{Scope and limitations.}
Two boundaries of our results should be kept explicit. First, while Theorem~\ref{thm:ce}, Corollary~\ref{cor:pd}, and Propositions~\ref{prop:m02}, \ref{prop:win}, and~\ref{prop:halfwin} are proved theorems, the numerical thresholds in Tables~\ref{tab:summary_K} and~\ref{tab:hw_tight} (such as $K \le 69$ for arbitrary $1\text{--}4$ alternatives at $q = 0.05$, or $K^*(0.001, \cA) = 86$) are uncertified double-precision evaluations over the exchangeable one-factor class. Whether multi-block null loadings or multi-factor covariances can lower these thresholds remains open (exploratory two-block searches collapsed to a single block, which is numerical evidence rather than proof). Second, the relative FDR inflation near the minimal failing $K$ is of order $10^{-5}$; our results pinpoint where the theoretical guarantee ceases to hold rather than suggesting large practical inflation at those dimensions.

\paragraph{Open problems.}
Three concrete problems emerge directly from this work:
\begin{enumerate}
  \item \textbf{Certifying an upper-bound threshold.} Turning even a single numerical threshold into a computer-assisted theorem---for instance, proving that the half-window bound stays below $1$ for all $b \in [0, 1)$ at $q = 0.001, K \le 85$ (which would establish $K^*(0.001, \cA) = 86$ rigorously), or proving the window bound stays below $1$ at $q = 0.05, K \le 69$---would close both ends of the problem within the exchangeable one-factor class. The main technical obstacle is the boundary $b \uparrow 1$, where the margin shrinks to $1/K^2$ and must be handled analytically.
  \item \textbf{Narrowing $4 \le K^*(0.05, \cG) \le 220$ under general covariance.} Pushing the lower end from $4$ to $5$ already requires resolving the four-dimensional two-sided Simes inequality at $q = 0.05$, which remains open beyond local neighborhoods of independence.
  \item \textbf{Rigorous small-$q$ limit.} Proving the heuristic $q \downarrow 0$ scaling limit and the three-regime classification in Section~\ref{sec:limit} would clarify whether $K = 44$ is the exact minimal single-alternative failure dimension across all $q \in (0, 1)$.
\end{enumerate}

\paragraph{Code availability and AI use.}
All scripts, exact parameter tables, adaptive step-size schedules, validation tests, and run logs are available at \url{https://github.com/whenpoem/bh-two-sided-counterexamples} (tag \texttt{v1.0}); file paths cited in this paper are relative to that repository (see Appendix~\ref{app:params} for exact commands, cell counts, and software versions). The author selected this problem from a set of candidate research directions and directed the project. The constructions, proofs, code, and computations were carried out by Claude Opus~5.5 (Anthropic). The manuscript was drafted with the assistance of Gemini~4~Neon (Google). The author has checked all proofs and computations, revised the manuscript, and takes full responsibility for its content.

\FloatBarrier

\vspace{1.2em}
{\color{accent!35}\noindent\rule{\textwidth}{0.5pt}}
\vspace{0.4em}
\appendix
\counterwithin{table}{section}

\section{Proofs}
\label{app:proofs}

\subsection{Proof of Corollary~\ref{cor:pd}}
\label{app:pd}

\begin{proof}
  Couple all $b_1 \in (0, 1]$ on a common probability space using the same $(Y, \varepsilon_1, \dots, \varepsilon_K)$. As $b_1 \uparrow 1$, $T_j(b_1) = \mu + b_1 Y + \sqrt{1 - b_1^2}\,\varepsilon_j \to \mu + Y$ almost surely for $j \in \{K - 1, K\}$, while the null statistics are unchanged. Because the BH rejection set depends only on the indicators $\ind{|T_i| \ge c_k}$ ($1 \le i, k \le K$), $\FDP(b_1)$ is constant for $b_1$ sufficiently close to $1$ on the event $\{|T_i(1)| \neq c_k \text{ for all } i, k\}$. Every $T_i(1)$ has a continuous (normal) distribution, so the complementary event has probability $0$; hence $\FDP(b_1) \to \FDP(1)$ almost surely. Since $0 \le \FDP(b_1) \le 1$, dominated convergence gives $\FDR(b_1) \to \FDR(1)$. By Theorem~\ref{thm:ce}, $\FDR(1) > q$, so $\FDR(b_1) > q$ for all $b_1 < 1$ sufficiently close to $1$. For any $b_1 \in (0, 1)$, every coordinate carries independent positive-variance noise, so the covariance matrix is strictly positive definite.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:m02}}
\label{app:m02}

\begin{proof}
  Let $U = 2\Phi(-|X_1|)$ and $V = 2\Phi(-|X_2|)$ be the two true-null $p$-values, and define $H(U, V)$ as the pointwise supremum of $\FDP$ over all realizations of the remaining $K - 2$ alternative $p$-values in $[0, 1]^{K-2}$. Then $\FDP \le H(U, V)$ holds pointwise.

  \emph{Step 1 (Combinatorial reduction; Lyu and Wang, 2026, Theorem~5.3).} For $c = 1, \dots, K - 1$, let $W_c \in [0, 1]^K$ be the replicate vector consisting of $c$ copies of $U$ and $K - c$ copies of $V$. We verify the pointwise inequality
  \[
    H(U, V) \le \frac{1}{K - 1} \sum_{c=1}^{K-1} \ind{\text{Simes test at level } q \text{ rejects } W_c},
  \]
  where the Simes test (Simes, 1986) rejects a vector $w$ if $w_{(j)} \le jq/K$ for some $j \in \{1, \dots, K\}$. Put $x = \min(U, V)$ and $y = \max(U, V)$. If $y \le q$, then $\max_j (W_c)_j \le q$, so every $W_c$ is rejected and the right-hand side equals $1 \ge H(U, V)$. If $y > q$, the larger null $p$-value is never rejected. Let $r = \min\{k \in \{1, \dots, K - 1\} : x \le kq/K\}$; if no such $k$ exists, both sides vanish. Otherwise, setting $r - 1$ alternatives to $0$ (and the rest to $1$) yields $R = r$ with one false discovery, while rejecting additional alternatives only lowers $\FDP$, so $H(U, V) = 1/r$. As $c$ ranges over $1, \dots, K - 1$, the multiplicity of $x$ in $W_c$ also ranges over $1, \dots, K - 1$; since $y > q$, Simes rejects $W_c$ if and only if $x$ appears at least $r$ times, so the right-hand side equals $(K - r)/(K - 1)$. Finally,
  \[
    \frac{K - r}{K - 1} - \frac{1}{r} = \frac{(r - 1)(K - r - 1)}{r(K - 1)} \ge 0.
  \]

  \emph{Step 2 ($\PRDS$ of two-sided replicate vectors).} If $|\rho| = 1$, then $U = V$ almost surely, every $W_c$ has all entries equal to $U$, and Simes rejects if and only if $U \le q$, which has probability $q$. If $\rho = 0$, $U$ and $V$ are independent, so every $W_c$ trivially satisfies $\PRDS$. For $0 < |\rho| < 1$, the joint density of $(|X_1|, |X_2|)$ on $[0, \infty)^2$ is proportional to
  \[
    \exp\!\left(-\frac{x^2 + y^2}{2(1 - \rho^2)}\right) \cosh(\kappa xy), \qquad \kappa = \frac{|\rho|}{1 - \rho^2} > 0,
  \]
  whose log-density has mixed partial derivative $\partial_{xy} \log f(x, y) = \kappa \tanh(\kappa xy) + \kappa^2 xy \operatorname{sech}^2(\kappa xy) \ge 0$. Hence $(|X_1|, |X_2|)$ is $\TP$ (the bivariate special case of Karlin and Rinott, 1981). Since $U$ and $V$ are identical decreasing transformations of $|X_1|$ and $|X_2|$, $(U, V)$ is also $\TP$, implying that $V$ is stochastically non-decreasing in $U$ and conversely. Therefore each replicate vector $W_c$ satisfies $\PRDS$ on all $K$ of its coordinates.

  \emph{Step 3 (Simes control).} By Benjamini and Yekutieli (2001, Theorem~1.2), any vector of $\mathrm{Unif}(0, 1)$ $p$-values satisfying $\PRDS$ on all coordinates has global-null BH FDR---equivalently, Simes rejection probability---at most $q$ (the theorem requires only uniform marginals and $\PRDS$, not distinct coordinates). Taking expectations in Step~1 gives $\FDR \le \E[H(U, V)] \le \frac{1}{K - 1}\sum_{c=1}^{K-1} \Prob(\text{Simes rejects } W_c) \le q$.
\end{proof}

\subsection{Proofs of Propositions~\ref{prop:win} and~\ref{prop:halfwin}}
\label{app:win}

\begin{proof}[Proof of Proposition~\ref{prop:win}]
  Fix a true null $i \in \cH_0$ and let $N$ denote the remaining $m_0 - 1$ null $p$-values. Recall that $R'_i$ is the step-up rejection count of the remaining $K - 1$ $p$-values at thresholds $t_2, \dots, t_K$. Because step-up rejection counts are coordinatewise non-increasing in every $p$-value, setting all $m_1$ alternative $p$-values to $1$ gives $R'_i \ge R'_0$ (the step-up count of $N$ at $t_2, \dots, t_{m_0}$), while setting all $m_1$ alternative $p$-values to $0$ gives $R'_i \le m_1 + R''_0$ (where $R''_0$ is the step-up count of $N$ at $t_{m_1+2}, \dots, t_K$). Both $R'_0$ and $R''_0$ depend solely on $N$. Since $p_i$ is conditionally independent of the remaining $K - 1$ $p$-values given $Y$, and the alternatives are conditionally independent of $N$ given $Y$, conditioning on $(Y, N)$ gives
  \[
    \sum_{k=1}^K \rho_k(Y)\,\Prob(R'_i = k - 1 \mid Y, N) \;\le\; \max_{R'_0 + 1 \le k \le R''_0 + m_1 + 1} \rho_k(Y).
  \]
  Taking conditional expectation over $N$ given $Y$, summing over all $m_0$ exchangeable nulls, and multiplying by $q/K$ in \eqref{eq:fdr_loo} yields $g(y) \le q (m_0/K) \E[\max_{R'_0+1 \le k \le R''_0+m_1+1} \rho_k(y) \mid Y = y]$. Combining with the trivial bound $g(y) \le 1$ yields \eqref{eq:win_bound}, and taking expectations over $Y$ completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:halfwin}]
  Write $\FDR = \E[g(Y)\ind{Y > 0}] + \E[g(Y)\ind{Y < 0}]$. On $\{Y > 0\}$, every alternative satisfies $p_j \le t_1$ almost surely, so for every $k \in \{1, \dots, K\}$ the count of $p$-values at or below $t_k$ is identical to that obtained by setting all alternative $p$-values to $0$; hence the BH rejection set is unchanged and $g(Y) = g_0(Y)$. On $\{Y < 0\}$, Proposition~\ref{prop:win} gives $g(Y) \le w(Y)$ pointwise, requiring only conditional independence of alternatives and nulls given $Y$. Replacing $(\varepsilon_i)_{i \in \cH_0}$ by $(-\varepsilon_i)_{i \in \cH_0}$ shows that the conditional distribution of $(|T_i|)_{i \in \cH_0}$ given $Y = y$ coincides with that given $Y = -y$; since $g_0$ sets alternative $p$-values to the constant $0$ and $w$ depends only on the true nulls, both $g_0$ and $w$ are even functions of $y$. Because $Y \sim \mathcal{N}(0, 1)$ is symmetric around $0$, $\E[g_0(Y)\ind{Y > 0}] = \tfrac{1}{2}\E[g_0(Y)]$ and $\E[w(Y)\ind{Y < 0}] = \tfrac{1}{2}\E[w(Y)]$. Summing and dividing by $q$ yields \eqref{eq:halfwin_bound}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:round} and Depth Bound}
\label{app:round}

\begin{proof}
  We induct on the depth of the computation DAG. Inputs have zero error ($d = 0$). Suppose two non-negative operands $a, b \ge 0$ have computed values $\hat{a} \in [a(1 - u)^{d_a}, a(1 + u)^{d_a}]$ and $\hat{b} \in [b(1 - u)^{d_b}, b(1 + u)^{d_b}]$. Because $a, b \ge 0$, before rounding the sum $\hat{a} + \hat{b}$ lies in $[(a + b)(1 - u)^{\max(d_a, d_b)},\, (a + b)(1 + u)^{\max(d_a, d_b)}]$ and the product $\hat{a}\hat{b}$ lies in $[ab(1 - u)^{d_a + d_b},\, ab(1 + u)^{d_a + d_b}]$. Rounding to nearest multiplies the exact result by a factor in $[1 - u, 1 + u]$ (and likewise for division by a positive integer), incrementing the exponent by at most $1$ along every path. By induction, the output satisfies $y(1 - u)^d \le \hat{y} \le y(1 + u)^d$.

  In \texttt{cert\_arb.py}, let $m = m_0 - 1$. Each of the $K - 1$ recursion layers computes powers $\underline{B}_j^e$ (at most $m$ multiplications), multiplies binomial coefficients with two factors ($2$ operations), and accumulates across counts $c$ (at most $m + 1$ additions), contributing at most $2m + 3$ operations per layer. Adding prefix sums for the conditional CDF ($K$ additions), the final inner sums over $c$ and $k$ ($m + 1 + K$ operations), initial rounding of binomial coefficients ($1$), and cell-probability weighting and summation (at most $3$) gives $d \le K(2m + 3) + 2K + m + 10$. Any subnormal underflow incurs at most an absolute error of $2^{-1074}$ per operation, tracked and subtracted separately (totaling $< 10^{-118}$ for $K \le 400$).
\end{proof}

\clearpage
\section{Supplementary Numerical Verification}
\label{app:num}

\subsection{Quadrature Cross-Checks and Positive-Definite Perturbations}

Table~\ref{tab:verify_quad} cross-checks every counterexample in Table~\ref{tab:ce} across two independent exact recursions---leave-one-out downward recursion (\texttt{blockfdr.py}) and upward $R = k$ recursion (\texttt{verify\_upward.py} in \texttt{main/}), which agree to $\le 5 \times 10^{-15}$ against brute-force multinomial enumeration at $K = 8, 12$---plus stratified GPU Monte Carlo ($10^9\text{--}10^{10}$ draws) bypassing all recursions.

\begin{table}[!htb]
  \centering
  \caption{Cross-verification of quadrature values ($\FDR/q$) by two independent recursions and direct stratified GPU Monte Carlo (B, C, D evaluated at the unrounded $q$ in Table~\ref{tab:exact_params}).}
  \label{tab:verify_quad}
  \small
  \begin{tabular}{@{}lccc@{}}
    \toprule
    ID & Leave-one-out recursion & Upward $R = k$ recursion & Direct GPU Monte Carlo \\
    \midrule
    I & $1.0000161274$ & $1.0000161274$ & --- \\
    G & $1.0000131683$ & $1.0000131683$ & --- \\
    H & $1.0014246566$ & ---            & $1.001386 \pm 0.000102$ ($10^9$) \\
    J & $1.0000389565$ & $1.0000389565$ & --- \\
    E & $1.0012399844$ & $1.0012399844$ & $1.001067 \pm 0.000154$ ($2\times 10^9$) \\
    F & $1.0000449490$ & $1.0000449490$ & --- \\
    A & $1.0014796153$ & $1.0014796153$ & $1.001329 \pm 0.000177$ ($10^{10}$) \\
    B & $1.0031887406$ & $1.0031887405$ & --- \\
    C & $1.0019939975$ & $1.0019939975$ & --- \\
    D & $1.0001609720$ & $1.0001609720$ & --- \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:pd_pert} documents positive-definite perturbations $T_j = \mu + b_1 Y + \sqrt{1 - b_1^2}\,\varepsilon_j$ ($b_1 < 1$) for Counterexamples~I, A, and~B, showing the smooth decay of $\FDR/q$ away from $b_1 = 1$.

\begin{table}[!htb]
  \centering
  \caption{Quadrature $\FDR/q$ under positive-definite alternative perturbations $T_j = \mu + b_1 Y + \sqrt{1 - b_1^2}\,\varepsilon_j$ (Counterexample~B evaluated at its unrounded $q$ in Table~\ref{tab:exact_params}).}
  \label{tab:pd_pert}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}lcccccccc@{}}
    \toprule
    ID & $b_1 = 1$ & $0.99999$ & $0.9999$ & $0.999$ & $0.99$ & $0.98$ & $0.95$ & $0.90$ \\
    \midrule
    I & $1.0000161$ & $1.0000159$ & $1.0000140$ & $0.9999966$ & ---         & ---         & ---         & --- \\
    A & $1.0014796$ & ---         & ---         & ---         & $1.0013063$ & ---         & $1.0005638$ & --- \\
    B & $1.0031887$ & ---         & ---         & $1.0031499$ & $1.0029618$ & $1.0026754$ & $1.0015440$ & $0.9991136$ \\
    \bottomrule
  \end{tabular}
\end{table}

\clearpage
\subsection{Exhaustive Window-Bound Verification}

Table~\ref{tab:win_allK} reports the exhaustive per-$K$ evaluation of the window upper bound (Proposition~\ref{prop:win}) below every threshold $K_{\mathrm{win}}$ across all $12$ pairs $(q, m_1)$. For most sub-threshold $K$, the supremum over $b \in [0, 1)$ is attained at the boundary $b \uparrow 1$ with value $(m_0/K)(1 + H_K - H_{m_0})$ (equal to $1 - 1/K^2$ when $m_1 = 1$); only the one to three integers immediately below $K_{\mathrm{win}}$ attain an interior maximum.

\begin{table}[!htb]
  \centering
  \caption{Exhaustive per-$K$ evaluation of the window upper bound (Proposition~\ref{prop:win}) below the first crossing $K_{\mathrm{win}}$. ``Boundary'' indicates attainment at $b \uparrow 1$ with limit $(m_0/K)(1 + H_K - H_{m_0})$.}
  \label{tab:win_allK}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}rrrrrrrr@{}}
    \toprule
    $q$ & $m_1$ & $K_{\mathrm{win}}$ & Tested $K$ & Attained at boundary & At $K = 20$ & At $K_{\mathrm{win}} - 1$ & At $K_{\mathrm{win}}$ \\
    \midrule
    $0.05$  & $1$ & $70$ & $4\text{--}69$ & $65/66$ & $0.99750$ & $0.99993$ & $1.00010$ \\
    $0.05$  & $2$ & $71$ & $5\text{--}70$ & $64/66$ & $0.99237$ & $0.99991$ & $1.00023$ \\
    $0.05$  & $3$ & $77$ & $6\text{--}76$ & $69/71$ & $0.98446$ & $0.99975$ & $1.00017$ \\
    $0.05$  & $4$ & $84$ & $7\text{--}83$ & $74/77$ & $0.97361$ & $0.99953$ & $1.0000035$ \\
    \midrule
    $0.01$  & $1$ & $45$ & $4\text{--}44$ & $40/41$ & $0.99750$ & $0.99979$ & $1.00022$ \\
    $0.01$  & $2$ & $51$ & $5\text{--}50$ & $44/46$ & $0.99237$ & $0.99998$ & $1.00066$ \\
    $0.01$  & $3$ & $57$ & $6\text{--}56$ & $49/51$ & $0.98446$ & $0.99927$ & $1.00008$ \\
    $0.01$  & $4$ & $64$ & $7\text{--}63$ & $54/57$ & $0.97361$ & $0.99919$ & $1.00006$ \\
    \midrule
    $0.001$ & $1$ & $35$ & $4\text{--}34$ & $30/31$ & $0.99750$ & $0.99985$ & $1.00059$ \\
    $0.001$ & $2$ & $41$ & $5\text{--}40$ & $34/36$ & $0.99237$ & $0.99966$ & $1.00075$ \\
    $0.001$ & $3$ & $47$ & $6\text{--}46$ & $39/41$ & $0.98446$ & $0.99899$ & $1.00023$ \\
    $0.001$ & $4$ & $54$ & $7\text{--}53$ & $44/47$ & $0.97361$ & $0.99968$ & $1.00095$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Small-\texorpdfstring{$q$}{q} Limit and General-Alternative Searches}

Table~\ref{tab:lim_q0} records the window and Type~A half-window bounds in the heuristic $q \to 0$ limit model of Section~\ref{sec:limit}.

\begin{table}[!htb]
  \centering
  \caption{Window and Type~A half-window bounds ($m_1 = 1$, maximized over $\sigma$) in the heuristic $q \to 0$ limit model. At $K = 43$, doubling quadrature nodes ($12 \to 24$) and halving cell width ($0.5 \to 0.25$) shifts the half-window bound by $< 10^{-7}$.}
  \label{tab:lim_q0}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}lcccccccc@{}}
    \toprule
    $K$ & $20$ & $21$ & $38$ & $40$ & $42$ & $43$ & $44$ & $46$ \\
    \midrule
    Window bound      & $0.99972$ & $1.00201$ & ---        & ---        & ---        & ---        & ---        & --- \\
    Half-window bound & ---       & ---       & $0.997031$ & $0.998298$ & $0.999441$ & $0.999972$ & $1.000478$ & $1.001422$ \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:gen_alt} summarizes the multistart search over a general single Gaussian alternative $T_K = \mu + \beta Y + \sqrt{1 - \beta^2}\,\varepsilon_K$ at $q = 0.001$ ($K = 85, 86$), showing monotone convergence to the boundary $\beta = 1$.

\begin{table}[!htb]
  \centering
  \caption{Maximum quadrature $\FDR/q$ over $(\mu, b_0)$ for a general single Gaussian alternative $T_K = \mu + \beta Y + \sqrt{1 - \beta^2}\,\varepsilon_K$ at $q = 0.001$ (by sign symmetry, $\mu, b_0, \beta \ge 0$ without loss of generality). All $15$ Nelder--Mead starts converged to $\beta \to 1$.}
  \label{tab:gen_alt}
  \footnotesize
  \setlength{\tabcolsep}{4.6pt}
  \begin{tabular}{@{}lcccccccc@{}}
    \toprule
    $K$ & $\beta = 1$ & $0.9999$ & $0.999$ & $0.99$ & $0.95$ & $0.90$ & $0.50$ & $0$ \\
    \midrule
    $85$ & $0.9999234$ & $0.9999216$ & $0.9999059$ & $0.9997499$ & $0.9990739$ & $0.9982635$ & $0.9920310$ & $0.9882353$ \\
    $86$ & $1.0000449$ & $1.0000432$ & $1.0000275$ & $0.9998718$ & $0.9991969$ & $0.9983878$ & $0.9921630$ & $0.9883721$ \\
    \bottomrule
  \end{tabular}
\end{table}

Finally, Table~\ref{tab:smallK_bdy} records exploratory single-alternative searches for $4 \le K \le 20$ ($q \ge 5 \times 10^{-4}$), where the maximum is attained on the boundary $b \uparrow 1, c = -1$.

\begin{table}[!htb]
  \centering
  \caption{Exploratory maximum $\FDR/q$ for $4 \le K \le 20$ ($q \ge 5 \times 10^{-4}$, $m_1 = 1$, general one-factor loading $c$) versus the boundary expression $1 - 1/(2K) - 1/(2K^2)$ attained as $b \uparrow 1, c = -1$.}
  \label{tab:smallK_bdy}
  \small
  \begin{tabular}{@{}lcccccccc@{}}
    \toprule
    $K$ & $4$ & $5$ & $6$ & $8$ & $10$ & $12$ & $16$ & $20$ \\
    \midrule
    Search maximum & $0.84375$ & $0.88000$ & $0.90278$ & $0.92969$ & $0.94500$ & $0.95270$ & $0.96680$ & $0.97375$ \\
    Boundary value & $0.84375$ & $0.88000$ & $0.90278$ & $0.92969$ & $0.94500$ & $0.95486$ & $0.96680$ & $0.97375$ \\
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier
\section{Exact Parameters and Reproducibility Specification}
\label{app:params}

Table~\ref{tab:exact_params} lists the exact parameters referenced in Theorem~\ref{thm:ce}, and Table~\ref{tab:cert_cmds} records the certification parameters, cell counts, error deductions, runtimes, and full-precision certified outputs (archived in \texttt{certarb\_final\_reaggregated.log} under \texttt{main/}). Computations ran on Windows 11 with an Intel Core Ultra 9 185H ($16$ cores, $22$ threads, $31.6$ GB RAM) using Python 3.11.15, NumPy 2.4.4, SciPy 1.17.1, Numba 0.67.0, and \texttt{python-flint} 0.9.0.

\begin{table}[!htbp]
  \centering
  \caption{Exact parameter specification for Theorem~\ref{thm:ce}. Decimal strings and fractions are parsed exactly by Arb.}
  \label{tab:exact_params}
  \scriptsize
  \setlength{\tabcolsep}{4.2pt}
  \begin{tabular}{@{}lrrllll@{}}
    \toprule
    ID & $K$ & $m_1$ & $q$ (Theorem~\ref{thm:ce}) & Unrounded $q$ (Table~\ref{tab:verify_quad}) & $\mu$ & $b_0$ \\
    \midrule
    A & $100$ & $1$ & $1/1000$                  & same                        & $6.24122827558536$  & $0.435368701424218$ \\
    B & $100$ & $2$ & $1.0679 \times 10^{-4}$   & $10^{-3.971461854835084}$   & $7.310522019665308$ & $0.5391889564524895$ \\
    C & $60$  & $1$ & $3.7004 \times 10^{-12}$  & $10^{-11.4317544539849}$    & $13.5$              & $0.7929783151673631$ \\
    D & $44$  & $1$ & $1.5084 \times 10^{-133}$ & $10^{-132.82149085951232}$  & $48.92553491439938$ & $0.9772385088179252$ \\
    E & $150$ & $1$ & $1/100$                   & same                        & $5.1961$            & $0.3240$ \\
    F & $86$  & $1$ & $1/1000$                  & same                        & $6.212166948980419$ & $0.43952739322924966$ \\
    G & $237$ & $1$ & $1/20$                    & same                        & $4.640486$          & $0.231594$ \\
    H & $400$ & $1$ & $1/20$                    & same                        & $4.775866$          & $0.222191$ \\
    I & $220$ & $2$ & $1/20$                    & same                        & $4.563563$          & $0.271154$ \\
    J & $124$ & $1$ & $1/100$                   & same                        & $5.15204$           & $0.328745$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!htbp]
  \centering
  \caption{Certification run specifications and outputs of \texttt{main/cert\_arb.py} (\texttt{dropped = 0} for all instances).}
  \label{tab:cert_cmds}
  \scriptsize
  \setlength{\tabcolsep}{4.0pt}
  \begin{tabular}{@{}llrrcccr@{}}
    \toprule
    ID & Step schedule & $Y_{\max}$ & Cells & $\max_k \Delta_k$ & Crit.\ adj. & Wall time (procs) & Certified $\FDR/q$ \\
    \midrule
    A & $10^{-4}$ uniform             & $7.0$  & $140{,}051$    & $3.55 \times 10^{-15}$ & $3.56 \times 10^{-14}$ & $36\text{ s}$ ($8$)   & $1.0012876676$ \\
    B & $10^{-4}$ uniform             & $8.0$  & $160{,}046$    & $3.55 \times 10^{-15}$ & $7.27 \times 10^{-15}$ & $113\text{ s}$ ($3$)  & $1.0029525414$ \\
    C & $10^{-4}$ uniform             & $9.5$  & $190{,}029$    & $3.55 \times 10^{-15}$ & $3.13 \times 10^{-22}$ & $64\text{ s}$ ($3$)   & $1.0016005306$ \\
    D & \texttt{deltas\_D.json}       & $27.0$ & $606{,}701$    & $1.42 \times 10^{-14}$ & $2.89 \times 10^{-141}$& $128\text{ s}$ ($3$)  & $1.0001014006$ \\
    E & $10^{-4}$ uniform             & $7.0$  & $140{,}073$    & $1.78 \times 10^{-15}$ & $6.17 \times 10^{-13}$ & $\approx 1\text{ m}$ ($8$) & $1.0009675086$ \\
    F & $5 \times 10^{-6}$ uniform    & $7.0$  & $2{,}800{,}042$& $3.55 \times 10^{-15}$ & $2.68 \times 10^{-14}$ & $\approx 7\text{ m}$ ($8$) & $1.0000358072$ \\
    G & \texttt{deltas\_G.json}       & $7.0$  & $14{,}253{,}563$& $1.78 \times 10^{-15}$& $5.77 \times 10^{-12}$ & $\approx 2.4\text{ h}$ ($8$)& $1.0000081574$ \\
    H & $5 \times 10^{-5}$ uniform    & $7.0$  & $280{,}295$    & $1.78 \times 10^{-15}$ & $1.65 \times 10^{-11}$ & $\approx 9\text{ m}$ ($8$) & $1.0009328512$ \\
    I & \texttt{deltas\_I.json}       & $7.0$  & $14{,}094{,}831$& $1.78 \times 10^{-15}$& $4.98 \times 10^{-12}$ & $\approx 2.0\text{ h}$ ($8$)& $1.0000101140$ \\
    J & $5 \times 10^{-6}$ uniform    & $7.0$  & $2{,}800{,}060$& $1.78 \times 10^{-15}$ & $4.23 \times 10^{-13}$ & $\approx 9\text{ m}$ ($8$) & $1.0000268353$ \\
    \bottomrule
  \end{tabular}
\end{table}


\begin{thebibliography}{99}
\setlength{\itemsep}{0.22em}
\small

\bibitem{Benjamini2010}
Benjamini, Y. (2010). Discovering the false discovery rate. \emph{Journal of the Royal Statistical Society, Series B}, 72(4), 405--416.

\bibitem{BH1995}
Benjamini, Y. and Hochberg, Y. (1995). Controlling the false discovery rate: a practical and powerful approach to multiple testing. \emph{Journal of the Royal Statistical Society, Series B}, 57(1), 289--300.

\bibitem{BY2001}
Benjamini, Y. and Yekutieli, D. (2001). The control of the false discovery rate in multiple testing under dependency. \emph{The Annals of Statistics}, 29(4), 1165--1188.

\bibitem{Dobriban2026}
Dobriban, E. (2026). The Benjamini--Hochberg procedure can fail to control the FDR for correlated two-sided Gaussian tests. \emph{Proceedings of the National Academy of Sciences}, 123(41), e2626267123. arXiv:2607.12208.

\bibitem{GS2026}
Ghosh, D. and Sarkar, S. K. (2026). Further results on controlling the false discovery rate in two-sided Gaussian mean testing. arXiv:2608.21267.

\bibitem{GBR2008}
Guo, W. and Bhaskara Rao, M. (2008). On control of the false discovery rate under no assumption of dependency. \emph{Journal of Statistical Planning and Inference}, 138(10), 3176--3188.

\bibitem{Johansson2017}
Johansson, F. (2017). Arb: efficient arbitrary-precision midpoint-radius interval arithmetic. \emph{IEEE Transactions on Computers}, 66(8), 1281--1292.

\bibitem{KR1981}
Karlin, S. and Rinott, Y. (1981). Total positivity properties of absolute value multinormal variables with applications to confidence interval estimates and related probabilistic inequalities. \emph{The Annals of Statistics}, 9(5), 1035--1049.

\bibitem{Lei2026}
Lei, L. (2026). How much can Gaussian dependence inflate the Benjamini--Hochberg procedure's FDR? arXiv:2607.14812v4.

\bibitem{LW2026}
Lyu, C. and Wang, R. (2026). On the false discovery rate of one-sided $p$-values under Gaussian dependence. arXiv:2611.19589.

\bibitem{ReinerBenaim2007}
Reiner-Benaim, A. (2007). FDR control by the BH procedure for two-sided correlated tests with implications to gene expression data analysis. \emph{Biometrical Journal}, 49(1), 107--126.

\bibitem{RV2011}
Roquain, \'{E}. and Villers, F. (2011). Exact calculations for false discovery proportion with application to least favorable configurations. \emph{The Annals of Statistics}, 39(1), 584--612.

\bibitem{Sarkar2023}
Sarkar, S. K. (2023). On controlling the false discovery rate in multiple testing of the means of correlated normals against two-sided alternatives. arXiv:2304.05261.

\bibitem{SG2026}
Shang, Z. and Guo, W. (2026). A dimension-free bound on the FDR of the Benjamini--Hochberg procedure under slowly decaying Gaussian correlations. arXiv:2611.32898.

\bibitem{Simes1986}
Simes, R. J. (1986). An improved Bonferroni procedure for multiple tests of significance. \emph{Biometrika}, 73(3), 751--754.

\bibitem{Zhang2026}
Zhang, X. (2026). Exact Simes inequalities for two-sided Gaussian tests. arXiv:2611.02513.

\end{thebibliography}
\end{document}